\documentclass[11pt]{article}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{8C361D}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={High Excursions in Collatz Trajectories and Cycles}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\bfseries NUMBER THEORY \quad / \quad DISCRETE DYNAMICS}\par\medskip
{\noindent\color{ink}\raggedright\huge\bfseries High Excursions in Collatz Trajectories and Cycles\par}
\medskip\noindent Akram Younso \quad Project director and contact \quad \href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}\par
\noindent{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}
\begin{abstract}
Among sufficiently long stretches of distinct odd Collatz states above a floor, more than one in twenty million exceed 5.8207 times the floor. The required length is the floor raised to the power 0.4999995. Using the curve-period irrationality theorem, this forces an ordinary peak greater than 17.4621 times the minimum in every positive cycle of sufficiently large minimum. The proof pairs differences of integer paths, counts integral lifts of cube directions and propagates simultaneous congruences across long blocks. The threshold is ineffective.
\end{abstract}
\section*{Height, frequency and period}

Write \(y_{i+1}=(3y_i+1)/2^{v_2(3y_i+1)}\) for the odd map on
positive odd integers. A date is a single application of this map.
The ordinary map instead applies \(3x+1\) at an odd input and
\(x/2\) at an even input. These clocks have different peaks.

\textbf{Theorem 1 (segments).} For all sufficiently large real \(M\),
consider \(k\) distinct consecutive odd states with minimum at
least \(M\). In each row with \(k\ge M^b\), the fraction of these
states strictly above \(FM\) exceeds the stated number of parts per
million. The last column is a strict upper bound on the exponent
in the counting argument if the conclusion fails, before a vanishing error.

{
\small
\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(F\) & \(b\) & Parts per million & Count exponent below \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
5.787 & 0.49999 & 41 & 0.49995583 \\
5.800 & 0.49999 & 24 & 0.49997366 \\
5.810 & 0.49999 & 11 & 0.49996203 \\
5.815 & 0.49999 & 5 & 0.49995766 \\
5.820 & 0.49999 & 0.4 & 0.49998618 \\
5.820 & 0.4999995 & 0.65 & 0.49999762 \\
5.8205 & 0.4999995 & 0.2 & 0.49999831 \\
5.8207 & 0.4999995 & 0.05 & 0.49999937 \\
\end{longtable}\normalsize
}

\textbf{Corollary 2 (cycles).} Using the irrationality exponent theorem
of {[}4{]}, all eight conclusions hold in one least period for \(M=m\)
the minimum of any sufficiently large positive cycle. In particular
the largest odd state exceeds \(5.8207m\), and the largest ordinary
state exceeds \(17.4621m\).

Indeed if there are \(K\) odd phases and \(S\) total halvings, multiplying
the odd equations gives
\[
 0<S/K-\log_2 3=K^{-1}\sum_i\log_2(1+1/(3y_i))
                   \le 1/(3m\ln 2).
\]
The curve-period field of {[}4{]} contains \(\ln b\) for \(b=2,3\).
Use the smooth affine curve with coordinate ring
\(\overline{\mathbb Q}[X,X^{-1}]\) and differential module free
on \(dX\). The path of evaluations at \(b^t\) has algebraic endpoints
and is smooth on every Laurent polynomial. Integrate \(X^{-1}dX\).
The quotient of the two periods is irrational by unique factorization.
Thus {[}4{]} gives a lower bound \(\gg K^{-2.000001}\) for the positive
difference above, including unreduced fractions. As
\(2.000001\cdot0.4999995<1\), this supplies the length threshold.
Use \(3y+1\) after the largest odd state. The argument gives no effective
cutoff and allows cycles making the required excursions.

\textbf{Context and proof plan.} We build on Freund\textquotesingle s calendar and box
recursion {[}1{]} and the integer-path method of orbit\_ledger {[}2{]}.
The latter gives more than five parts per million above \(5.67m\)
on the odd clock for large cycles. The segment exponent matters
when comparing these statements. For example {[}2{]} uses \(0.49997\),
whereas our largest threshold needs \(0.4999995\). Our changes
are a second conditional pairing of differences, a weighted
direction count retaining the number of integral lifts, and a
simultaneous transfer through up to 5,320 dates. We include the
integer-path proof so the only outside theorem for the segment
bound is the finite-place Subspace Theorem {[}3{]}.

The estimates are organized into five parts. Part A reads signed paths.
Part B converts height restrictions into finite alphabets and gives
the elementary box prices. Part C refines the entropy bound. Part D
uses fractional powers of direction counts. Part E replaces the two
smallest positive rows by long transfers and adds the costs.
Equation numbers restart within each part. A price is a base-two
logarithmic upper bound, or a weighted sum of these, unless another
base is specified.

\section*{A. Reading signed paths}

Use integer paths of length \(H\le LN\) with common
\(a_i\in\{1,2\}\). Set
\[
 A_{s:t}=\sum_{i=s}^{t-1}a_i,\qquad
 Q_{s:t}=2^{A_{s:t}},\qquad \gamma=\log_2 3 .
\]
Assume \(A_{s:t}=\gamma(t-s)+O(1)\) on every interval,
\(|X_i|\ll 3^N\) and \(|2^{a_i}X_{i+1}-3X_i|\ll1\).
All constants, \(L\), the interval count bound and \(\eta>0\)
are fixed independently of \(N\). The offset on \([s,t)\) is
\[
             Q_{s:t} X_t - 3^{t-s}X_s .
\]
The same setup allows signed combinations of a fixed number of
these paths with bounded integer coefficients.

\textbf{Claim.} If two paths have equal offsets on each of a bounded
number of disjoint intervals of total length at least
\((1+\eta)N\), then their states differ by \(O(H+1)\) at
\emph{every} date. They need only agree on the \textbf{whole} offset of
each interval. The constants are uniform in the locations of
the intervals and the exponents.

\subsection*{Proof}

Write \(x\) for the difference and
\(Z(t)=Q_{0:t}3^{H-t}x_t\). A single step changes \(Z(t)\)
by \(O(3^H)\), by the discrepancy hypothesis. Thus
\[
 |Z(t)-Z(0)|\ll H3^H,\qquad |Z(t)|\ll 3^{H+N}.
\]
Suppose the claim fails and pass to a sequence with \(N\to\infty\)
and \(|x_0|/(H+1)\to\infty\). The preceding estimates allow using
date zero here no matter which date witnessed failure.
Take a fixed number \(b\) of nonempty intervals \([l_i,u_i)\)
along a subsequence and set \(z_i=Z(l_i)\).
We have
\[
     Q_{0:u_i}\,3^{H-l_i}\mid z_i,\qquad
     z_i/Z(0)\longrightarrow 1.
\]
Indeed \(Q_{l_i:u_i}\mid x_{l_i}\) by the zero offset and coprimality.

Take a rational subspace \(V\subseteq\mathbb Q^b\) of least
dimension \(r\) containing infinitely many vectors \(z\) in
the sequence. Restrict to that subsequence. Its real span
contains the all-ones vector by the displayed limit, so no
coordinate functional vanishes on \(V\).

Select two bases of the coordinate functionals on \(V\). For
\(I_2\) take an independent set greedily in decreasing order
of \(u_i\). For \(I_3\) do the same in increasing order of
\(l_i\). Pass to a subsequence with the same choices of indices.
We have
\[
        \sum_{i\in I_2}u_i-\sum_{i\in I_3}l_i
            \ \ge\ \sum_{i=1}^b(u_i-l_i).                     \tag{1}
\]
To see this, at \(0\le j<H\) let \(P=\{i:u_i>j\}\) and
\(R=\{i:l_i\le j\}\). By greediness, the selected counts in
these sets are their ranks. Together the sets cover all indices.
On a covered date they share a nonzero coordinate functional.
Consequently \(\operatorname{rk}P+\operatorname{rk}R-r\) is
nonnegative everywhere and at least one on the union of the
intervals. Summing proves (1).

Use any \(r\) independent coordinates as integer variables for
\(z\) on \(V\). All coordinate functionals are fixed rational
linear forms in these variables. At 2 and 3 use the two selected
bases. Their combined product of absolute values is at most
\[
  2^{-\sum_{I_2} A_{0:u_i}}\,
  3^{-rH+\sum_{I_3} l_i}
       \ll 3^{-rH-(1+\eta)N}.
\]
At infinity take one of the variables and the differences of
the others from it. These forms are independent and their
product in absolute value is \(O(3^{rH+N}(H+1)^{r-1})\).
The full product is exponentially small in \(N\), whereas
the maximum of the variables is at most exponential for fixed
\(L\). For \(r=1\) this contradicts the product formula for a
nonzero integer. Otherwise the
finite-place Subspace Theorem, Bilu, Theorem 2.3
puts these points in finitely many proper rational subspaces.
One contains an infinite subsequence, contrary to minimality.
This proves the claim.

\subsection*{Information cost}

Suppose a partition has \(O(1+H/\sqrt N)\) blocks. Fixing
the observations in the claim leaves \(O(H+1)\) possible
integer values at each block endpoint. Thus the entire list of
endpoint states has at most
\(2^{O_L(\sqrt N\log(N+2))}=2^{o(N)}\) choices. This holds for
any probability law and under any additional conditioning.
All block offsets follow from those endpoint states. We do
not deduce that the steps \emph{inside} the blocks are determined.

The fixed number of separated intervals matters. The dimension
and the finite list of possible forms in the Subspace Theorem
are fixed before \(N\) tends to infinity. This argument gives
no uniform estimate for a growing number of intervals and
no effective starting value of \(N\).

\section*{B. Integer paths, clipping and small alphabets}

\subsection*{1. The input from integer paths}

Logs in this part are binary. Write \(\gamma=\log_2 3\).
For a finite set \(U\) of offsets in an abelian group, let
\(B_{r,s}(U)\) count \(s\) ordered origins \(z_i\) and \(r\)
directions \(b_j\) with all \(z_i+\omega\cdot b\) in \(U\) for
\(\omega\in\{0,1\}^r\). Include repeated vertices. Use the rows
\[
 B_0=|U|,\quad B_1=B_{1,3},\quad B_r=B_{r,2}\quad(2\le r\le8).
\]
Thus row 1 is three ordered pairs with the same displacement.
Row \(r\ge2\) is the ordinary cube of dimension \(k'=r+1\)
by using the difference between the two origins as one more
direction. Write \(v_r=1,6,8,16,\ldots,512\) for the corresponding
numbers of vertex occurrences.

For clarity, the mixed inequality used below says that prescribing
different sets at different vertices costs at most the geometric
mean of their homogeneous counts. For a cube use independent
variables \(x_{j,0},x_{j,1}\) and put the vertex at the sum of
the selected entries. For the three pairs use two axes with
three and two choices. This samples origins and directions
uniformly on a finite group. Condition on all but one axis and
apply Hölder over the conditioned variables to the product of
the separate slice averages. Repeating on each axis gives the
claim. Integer counts follow by reducing modulo a sufficiently
large number. Translations of the vertex sets can be unrelated.
In particular we can remove arbitrary fixed translations of a
\textbf{whole group of dates} before estimating its homogeneous count.

Start the coefficient vector at \(c=(1)\). For \(s=2\) seven
times then \(s=3\) once, replace it by
\[
 \left(\frac{1-\tau}2,\frac{c_0}{2s},\frac{c_1}2,\ldots\right),
 \qquad \tau=c_0/s+\sum_{j>0}c_j.
\]
Write \(P(U)=\sum c_r\log B_r(U)\) for the final vector.
Then \(\sum c_r v_r=43/12=:\Omega\).

Here is the starting estimate, adapted from
rStation 515, Lemma 3 and Appendix A.
For \(N=\lceil\log_3 M\rceil,\ H=LN\) and a sufficiently large
\textbf{fixed} integer \(L\), consider \(q\) integer paths of \(H\) steps
whose states are distinct across the paths at each given date.
Assume their common exponents \(a_i\in\{1,2\}\) satisfy
\(A_{s:t}:=\sum_{i=s}^{t-1}a_i=\gamma(t-s)+O(1)\), and
\[
 |X_i|\ll 3^N,\qquad 2^{a_i}X_{i+1}=3X_i+O(1).
\]
Use blocks of length at most \(J=\lceil\sqrt N\rceil\), with
\(O(1+\ell/J)\) blocks meeting any \(\ell\)-date interval.
Let \(U_B\) contain all possible
\(2^{A_{s:t}}X_t-3^{t-s}X_s\) on \(B=[s,t)\), with
\(\log|U_B|=O(t-s)\). Then
\[
 \frac{\log q}{N}
 \le \frac1H\sum_B P(U_B)+10^{-6}+o(1).                         \tag{1}
\]
Part C proves this recursion with arbitrary positive tolerance before the final improvements. Part A uses the finite-place Subspace Theorem to
separate possible differences of paths agreeing in the future.
All insertions and the tolerance are chosen before fixing \(L\).

\subsection*{2. Passing to bounded digits}

Suppose a row fails for unbounded \(M\). Use \(\lambda\) equal
to its parts per million divided by \(10^6\), and
\(\lambda'=\lambda+10^{-9}\). Call \(y_i>FM\) high.
Skip single high starts and take disjoint windows of \(H\)
departures starting low whenever possible, keeping a final endpoint.
The windows with at most \(\lambda'H\) high departures cover at
least \((1-\lambda/\lambda')k-O(H)\) positions. This gives
\(\gg k/H\) usable starts.

Write
\[
 \log(y_i/M)=h_i+\theta_i,\quad 0\le\theta_i<1,\quad
 a_i=\lfloor\theta_i+\gamma+\log(1+1/(3y_i))\rfloor,\quad
 Y_i=2^{2-h_i}y_i .
\]
Then \(Y_i\in[4M,8M)\),
\(2^{a_i}Y_{i+1}=3Y_i+2^{2-h_i}\) and the true number of halvings
is \(a_i+h_i-h_{i+1}\ge1\). The phase follows rotation by
\(\gamma\) with total error \(O(H/M)\) modulo one. Set
\(v=\log(F/4)\) and \(C_i=2\) for \(\theta_i\le v\), otherwise 1.
High means \(h_i>C_i\). Put \(X_i=\lfloor Y_i\rfloor\).
This gives the bounded digits and discrepancy in (1). Low starts
have distinct integral \(Y_0\) since their odd parts recover \(y_0\).
The estimate \(X_i=3^i2^{-A_{0:i}}X_0+O(H+1)\), with leading
factor bounded away from zero, permits spacing the starts by a
large constant times \(H+1\). This ensures distinctness at every
date and costs only \(O(\log H)\) bits.

The displacement estimate above follows by unrolling the equation and using \(2^{A_{s:t}}\asymp 3^{t-s}\). The floor changes each digit by a bounded amount. We detail the remaining losses from \href{https://rstation.ai/problems/collatz/papers/515/v1}{the window and clipping
argument, Secs. 4.2--4.3}.
Fix the initial phase bin of length \(1/H\) and all actual exponents
and caps. Relative to the nominal rotation from a representative
of the bin, only dates within \(O(1/H+H/M)\) of finitely many
cuts can be ambiguous. Uniform equidistribution of an irrational
rotation gives \(o(H)\) such dates, also for the partition in Sec. 3.
Use a representative avoiding cut endpoints. This costs \(o(N)\)
bits for fixed \(L\).

From a low cut go to the last available low cut within the next
\(J\) dates, giving a good block. If none exists, split the gap
to the next low cut or the end at intervals of \(J\), calling
the pieces bad. Two adjacent good blocks have total length \(>J\).
The construction gives the required local block count. Fix these
cuts and the high count of each good block for \(o(N)\) bits.
For a bad fraction \(\beta\) of dates, at most
\((\lambda'-\beta)H+o(N)\) high dates remain on good blocks.
A bad block of length \(\ell\) costs at most
\(\gamma\ell+O(\log(J+1))\), since its integer offsets have size
\(O((\ell+1)3^\ell)\) and \(P(U)\le\log|U|\) by the insertion
recursion.

On each good block clip the heights at the caps, writing
\(\bar h_i=\min(h_i,C_i)\), \(r_i=h_i-\bar h_i\). We have
\[
 \bar h_{i+1}\le\bar h_i+a_i-1,\qquad
 0\le r_{i+1}\le r_i+D_i,\qquad
 D_i=a_i-1+C_i-C_{i+1}\in\{0,1\}.
\]
Indeed \(a_i=1\) requires \(C_i=2\), and at \(a_i=2\)
the phase decreases. The two endpoints are low. Thus the
actual offset equals
\[
 Z_{s:t}=\sum_{i=s}^{t-1}3^{t-1-i}2^{A_{s:i}+2-\bar h_i}          \tag{2}
\]
plus a translation depending only on the residual word, since
a changed term has \(\bar h_i=C_i\). Both endpoints are integral,
so the translation is integral for a realized word.

For \(0<z<1,\ T=1/(1-z)\), the identity
\(\sum_{j=0}^{r+D}z^{[j>0]}T^j=T^{r+D}\)
bounds the number of residual words with \(u\) high departures
by \(z^{-u}T^{\sum D_i}\). Here \(\sum D_i=(\gamma-1)\ell+O(1)\).
Assign a translation at each vertex and apply the mixed inequality.
Thus the total extra cost per date over good blocks is at most
\[
     \Omega((\gamma-1)\log T+(\lambda'-\beta)\log(1/z))+o(1).
                                                                    \tag{3}
\]
The residual choices are charged inside the blocks. Fixing them
across a whole window would be too expensive.

\subsection*{3. Return words and their grouping}

The following partition is useful precisely at and above
\(F_0=729/128\). Define
\[
 u=2-\gamma,\quad b_0=2\gamma-3,\quad
 a=u-2b_0=8-5\gamma,\quad d=b_0-2a=12\gamma-19,\quad
 e=\log(F/F_0).
\]
Then \(3d<a<4d\), \(d<e<a-2d\), \(u<v<1-u\) and
\(v=u+a+d+e\). Letters record (exponent, cap).
Write \(A=(1,2),\,B=(2,1),\,S_j=(2,j)\), and let \(P=AB\)
in word expressions.

Use the nominal rotation. Its interval frequencies are uniform in the starting point by the geometric-sum proof of Weyl equidistribution. A finite union of shrinking intervals around fixed cuts consequently has frequency tending to zero. At phase \(u+x,\ 0\le x<b_0\),
one \(S\) leads to phase \(x\). While below \(u\), two letters
\(P\) increase the phase by \(b_0\), with the intervening phase
above \(v\). The return word to \([u,u+b_0)\) is \(SP^3\)
if \(x<a\) and \(SP^2\) otherwise. Its new coordinate is
\(x-a\bmod b_0\). Join each seven-date word to its preceding
five-date word. This is possible since \(2a<b_0\). On the
remaining section \([a,b_0)\) the two rules are now

\begin{itemize}
\tightlist
\item
  \(x\ge 2a\) gives a single five-date word and \(x'=x-a\).
\item
  \(a\le x<2a\) gives a twelve-date word and \(x'=x+d\).
\end{itemize}

The cap of an initial \(S\) is 2 precisely up to
\(x=a+d+e\), ignoring the finitely many partition endpoints.
In particular, at \(x=2a+r,\ 0\le r<d\), the single word
\(L=S_1P^2\) is followed by twelve-date words beginning at
\(a+r,a+r+d,\ldots\) until reaching \(2a\). The first of them
is \(E=S_2P^2S_2P^3\). For the remaining words use
\(E=S_2P^2S_2P^3\) at starts with coordinate at most \(a+d+e\)
and \(D=S_1P^2S_2P^3\) otherwise. Part D gives the resulting five
group frequencies. A word ends after its last departure. The label \(D\) here denotes a word, distinct
from the one-date letter used later in Part E.

End fragments have bounded
length. On good blocks fix all clipped heights in fragments and
in any group meeting an ambiguous date. This costs \(o(N)\)
bits. We count the remaining whole groups with all allowed
internal transitions. We can drop transitions from one group
to the next. All the previous selections together still leave
\(q\ge k\,2^{-o(N)}\) paths in (1).

\subsection*{4. Moving the first bit}

Each complete group begins and ends at a cut with cap 1.
Its contribution before external scaling is \(Z/2\), using
(2). For consecutive such groups with normalized values \(V,W\)
and second length \(\ell\), concatenation gives
\(3^\ell V+2^{A_{\rm first}}W\).
The modulus of a group is \(2^{A_{\rm group}}\). To count a
box of integer offsets, subtract the fixed contributions, then
reveal whole groups in date order. Divide the box equations by
the common starting power of two and reduce modulo the group
modulus. Terms from later groups disappear and the common
factor from future powers of three is a unit. The solutions
at each stage, if any, are a translate of the box equations.
The mixed inequality thus bounds the cost by that group\textquotesingle s
homogeneous modular count. The residue at each vertex recovers
the word. In (2) the binary exponents are strictly increasing
by the clipped transition, and at the first differing height
the smaller exponent detects the difference. Since the final
letter is \(B\), this smaller exponent is strictly below
\(A_{\rm group}+1\). This also justifies retaining exact earlier
values between groups. The argument works across fixed fragments.

Set \(t=3^{12}=531441\) and \(n=2^{19}=524288\).
The exponent sums on the five- and twelve-date words are 8 and
19, respectively. Write \(V=Z_L/2\). For any twelve-date word
let \(c\) be 1 if it starts at height 2 and 0 otherwise, and put
\[
                 H_c=(Z_{12}-tc)/2 .
\]
This is integral since the first digit alone determines the
parity. We also use \(H_c\) to denote the alphabet. \(H_0\)
is exactly the alphabet of \(D\). The last height of \(L\)
equals 0 or 1. Only a final 1 allows \(c=1\). This gives
\[
     Z_{LE}/2=t(V+128c)+256H_c .                               \tag{4}
\]
The lower letter \(V+128c\bmod256\) has \textbf{41} possibilities,
30 tagged zero and 11 tagged one, all distinct. Allowing a tag
one at every one of the 30 positions would lose the gain.

For \(LEE\) write \(s\) for the corresponding bit of the second
\(E\). In place of (4) we get
\[
    Z_{LEE}/2=t\big(t(V+128c)+256(H_c+2^{18}s)\big)+2^{27}H_s.
                                                                    \tag{5}
\]
For \(s=1\) the last height of the first \(E\) must be 1.
Let \(H_c^+\) include \(H_c\) and exactly these additional
half-modulus shifts. The residues remain distinct, so the low
choice determines \(s\). The construction is checked in
the scalar replay.

{
\small
\begin{longtable}[]{@{}lrl@{}}
\toprule\noalign{}
Alphabet & Size & Description in the C replay \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(H_0\) & 4141 & kind 1 \\
\(H_1\) & 2625 & kind 3 \\
\(H_0^+\) & 5657 & kind 5 \\
\(H_1^+\) & 3586 & kind 7 \\
\end{longtable}\normalsize
}

The C replay uses the raw odd alphabet before subtracting \(t\)
and halving in kinds 3 and 7. Translation preserves all homogeneous
counts. Even residues modulo \(2^{20}\) are a copy of the residues
modulo \(n\), and integer doubling also preserves the equations.

\subsection*{5. Keeping the face carries on the following words}

Consider a fixed row \(r>0\). Once an initial part satisfies the
box equations modulo its modulus \(m_0\), choose integral lifts
of the origins and directions in those equations. Subtract the
lifted box from the true vertices and divide by \(m_0\), obtaining
integer translations \(z_j\) indexed by vertices. For row 1 use
the differences of the three parallel displacements. For the
other rows use the alternating sums on the square faces. These
are the \textbf{carries} of the array \(z\). They all vanish exactly
when the prior vertices already form an integer box, since
in a cube all parallel edges then have the same increment.

After appending \(D\) with vertex values \(Y_j\in H_0\), the
new test is that \(Y_j+t z_j\) form a box modulo \(n\).
Demanding an integer box instead gives precisely the transitions
to all carries zero. A carry \(h\) on a given face becomes
\((th+\partial Y)/n\) where \(\partial\) is its alternating
sum. For row 1 use the corresponding four entries.

Every incoming carry to a \(D\) has absolute value at most 80.
Indeed the ranges of \(V\) and \(Z_E\) are 523 and 5913325.
After \(LE\) we may use the bound
\(2(523t+128\cdot5913325)/2^{27}<16\). Appending any further
twelve dates maps an upper bound \(R\) to at most
\((tR+5913325)/n\), since the normalized range is at most
\(5913325/2\). Even three such updates remain below 80.
This argument uses the original (unshifted) vertices of the
group, so (5) does not enlarge the bound.

Write \(B\) for \(B_r(H_0)\) modulo \(n\), \(Z\) for the
integer count and \(z_0=Z/B\). With zero incoming carries,
the total number of extensions is \(B\), of which \(Z\) are exact.
With a nonzero carry we bound those two quantities by
\(\rho_m B\) and \(\rho_z Z\), respectively. Here is how the
two factors are obtained. Perform the calculation separately on
the cyclic group and on the integers.

\begin{itemize}
\tightlist
\item
  For row 1 let \(R(u)\) count pairs at signed difference \(u\).
  The three pairs at a common displacement now have three shifts
  which are not all identical. Choose a shift distinct from the
  other two. Keeping its factor, bound the product of the other
  two by the mean of their squares. The extension count is at most
  \(\max_{1\le h\le80}\sum_u R(u)^2R(u+th)\). Symmetry handles
  either sign. Divide by the corresponding homogeneous count.
\item
  For row \(r\ge2\) take an axis of a face with nonzero carry.
  Let \(F(u)\) count the \((k'-1)\)-cubes in
  \(H_0\cap(H_0-u)\). There are \(p=2^{k'-1}\) parallel edges
  along the chosen axis. Fixing their shared translated increment
  \(u\), the allowed starting vertices are translates of the
  respective intersections. The mixed inequality in dimension
  \(k'-1\) gives the bound
  \(\prod_{j=1}^p F(u+a_j)^{1/p}\).
  Two shifts differ by \(th\) for \(1\le |h|\le80\).
  Sum in \(u\) by Hölder, combining this pair with exponent \(p/2\)
  and using exponent \(p\) elsewhere. Since \(\sum F\) is the
  homogeneous count, the required factor is at most
  \[
       \left(
       \max_{1\le h\le80}
       \frac{\sum_u\sqrt{F(u)F(u+th)}}{\sum_u F(u)}
       \right)^{2/p}.                                          \tag{6}
  \]
  The nonzero shifts remain nonzero modulo \(n\). Integer sums
  use zero outside the support.
\end{itemize}

The two bounds in a row concern the same transition. They may
be used together because the additional future cost for an
exact lift is nonnegative. Start \(X_0=Y_0'=1\) and put
\[
 X_{j+1}=Y_j'+z_0(X_j-Y_j'),\qquad
 Y_{j+1}'=\rho_mY_j'+\rho_z z_0(X_j-Y_j').                       \tag{7}
\]
After dividing by \(B^j\), these bound the cost of \(j\) following
\(D\)\textquotesingle s given zero and nonzero incoming carries, respectively.
The replay checks \(0<Y_j'\le X_j\) for the three iterations.
In (7) the symbols stand for upper bounds and use the explicitly
rounded factors, so no monotonicity assumption on an unknown
true continuation cost is needed.

\subsection*{6. Combining the cuts}

Let \(D_r,O_r\) be the modular counts of \(H_0,H_1\) and
\(D_r^+,O_r^+\) those of the extended alphabets. In the 41-element
alphabet count lower boxes by the number of occurrences of tag
one, repeated vertices included. Call this histogram \(N_r(i)\).
Write
\[
  M_r(A,B)=\sum_i N_r(i) A^{1-i/v_r} B^{i/v_r},\qquad
  C_r=M_r(D_r,O_r),\qquad C_r^+=M_r(D_r^+,O_r^+).
\]
For \(LE\) reduce (4) first modulo 256. Given that lower box,
the next count is a box on the possibly different alphabets
\(H_c\) with known translations, so its cost is at most the
geometric mean above. If the output is to have zero carries,
use the integer mixed inequality at that step. This costs a
fraction at most
\[
 w=\max\{B_r^{\mathbb Z}(H_0)/D_r,\
             B_r^{\mathbb Z}(H_1)/O_r\}
\]
of the same upper bound. For \(LEE\) first use the two lower
cuts in (5), which together cost at most \(C_r^+\). The last
\(H_s\) then costs at most \(D_r\) in all and \(wD_r\) for the
exact lifts, since \(O_r\le D_r\). This last estimate allows
arbitrary incoming translations. In particular we need no
independence of two consecutive high starts.

For \(r>0\), use \(L_j=Y'_j+w(X_j-Y'_j)\) with (7). The three
group costs in this row, in table order, are bounded by
\[
        C_rD_r^2 L_2,\qquad C_rD_r^3 L_3,\qquad C_r^+D_r^3 L_2.
                                                                    \tag{8}
\]
For \(r=0\) the first two counts are \(C_0D_0^2,C_0D_0^3\)
and the last is
\((C_0D_0+(C_0^+-C_0)O_0)D_0^2\). Indeed the added lower
elements require \(s=1\). Here \(C_0=153105\) and \(C_0^+=209156\).

\section*{C. Pairing differences and counting their lifts}

\subsection*{1. The improved integer-path inequality}

Use the integer paths, blocks, \(H=LN\), offsets \(U_B\),
boxes \(B_j\), coefficients \(c_j\) and logarithms to base 2
of Part B, Sec. 1.
For a nonempty finite set \(U\) of offsets put
\[
 U[d]=U\cap(U+d),\quad R(d)=|U[d]|,\quad
 A(h)=\sum_d R(d)^2 R(d-h)^2,\quad W(U)=\sum_h A(h)^3 .
\]
Thus \(B_1(U)=\sum_d R(d)^3\). Our replacement for \(\log B_1\) is
\[
              Q(U)=\tfrac13\log B_1(U)+\tfrac16\log W(U).       \tag{1}
\]
It cannot be worse. Applying Hölder to
\(R(d)R(d-h)\), \(R(d)\), \(R(d-h)\) with exponents \(3,3,3\)
and summing the cubed result over \(h\) gives \(W\le B_1^4\).
The number of vertex occurrences is 24 for \(W\), so the total
charge for translations stays \(6/3+24/6=6\) in (1).

Write \(P_*(U)\) for the final price after seven insertions with
\(s=2\) and one with \(s=3\), replacing its last three-pair
logarithm by (1). For every fixed \(\epsilon>0\), for all
sufficiently large fixed \(L\), the number \(q\) of paths
distinct from one another at each date satisfies
\[
  \log q\ \le\ L^{-1}\sum_B P_*(U_B)+(\epsilon+o(1))N .         \tag{2}
\]
We give the entropy argument, including the averaging, below.

\subsection*{Reading lists}

Use Shannon entropy \(\mathcal H\) in bits. We use subadditivity,
the chain rule and the elementary weighted bound
\(\mathcal H(Z)+\mathbb E\log f(Z)\le\log\sum_z f(z)\)
for weights positive on the support. The last bound is Jensen\textquotesingle s
inequality for \(\log(f(Z)/\Pr(Z))\), with the denominator
evaluated at the sampled outcome.

Fix \(0<\tau<1\) and small \(\eta>0\). Consider a past interval
\(I\) of length \(L_0N\) followed by a future interval \(J\)
of length \(\lceil(1-\tau+\eta)N\rceil\).
Use the original blocks, cut at the ends of the intervals.
Give cut pieces all bounded-digit offsets there. The discrepancy
condition bounds each such offset on \(\ell\) steps by
\(O((1+\ell)3^\ell)\), so a bounded number of cuts costs
\(O(\sqrt N)\) bits at any fixed stage.

Let \(D\) be the random list of all boundary states on \(I\)
of a signed difference path whose \textbf{whole} offset on \(J\)
vanishes. Write \(d_B\) for its signed offset in block \(B\)
of \(I\). By the separated-interval lemma,
observing the offsets of this list over any interval of
\(\lceil(\tau+\eta)N\rceil\) dates in \(I\), expanded to
enclosing blocks, determines \(D\) up to \(2^{o(N)}\) choices.
Consequently
\[
 \mathcal H(D)\le \frac{\tau}{L_0}\sum_{B\subset I}
             \mathcal H(d_B)+E_N,\qquad
 E_N=O((\eta+1/L_0)N)+o(N).                                    \tag{3}
\]
Here and below constants in the \(o(N)\) may depend on all
fixed parameters, including \(L\). For (3) average over the
possible starting dates in \(I\). More generally a window of
length \(\lceil\delta N\rceil\), \(0<\delta\le 2\), meets a
given block for at most \(\delta N+O(\sqrt N)\) starts. There
are \((L_0-O(1))N+O(1)\) available starts even if we exclude a
specified interval of length \(O(N)\) and the windows meeting
it. Each local entropy is \(O(|B|)\). This proves the claimed
error for \(\delta=\tau+\eta\) and applies equally to conditional
entropies and other fixed fractions below.

\subsection*{Pairing the differences}

Now assume \(R_B(d_B)>0\) on the support, with \(R_B\) formed
from \(U_B\). We claim the stronger weighted inequality
\[
 \mathcal H(D)+\frac{\tau}{L_0}\sum_{B\subset I}
                   3\mathbb E\log R_B(d_B)
   \le \frac{\tau}{L_0}\sum_{B\subset I} Q(U_B)+O(E_N).          \tag{4}
\]

Fix a window of \(\lceil 2\tau N/3\rceil\) dates in \(I\)
expanded to whole blocks, and let \(S\) be its list of offsets.
Sample \(D,D'\) independently conditional on a common sample of
\(S\). Both marginals retain their original law. Put \(E=D-D'\)
componentwise and \(e_B=d_B-d'_B\). For this placement,
\[
  2\mathcal H(D)=\mathcal H(S)+\mathcal H(E)+\mathcal H(D\mid E).
\]
Indeed \(S\) is a function of either list and the pair is
equivalent to \((D,E)\).

\begin{itemize}
\tightlist
\item
  \(E\) has zero whole offset on both the chosen window and
  \(J\). Any disjoint third observation in \(I\) of
  \(\lceil(\tau/3+\eta)N\rceil\) dates, expanded to blocks,
  determines \(E\) up to \(2^{o(N)}\) possibilities. In using
  the interval lemma one can take any representatives of the
  lists on \(I\cup J\). Avoid the expanded second window.
\item
  Given \(E\), read \(D\) as in (3). For each observed block
  \(\mathcal H(d_B\mid E)\le\mathcal H(d_B\mid e_B)\).
\end{itemize}

Average these two estimates for each fixed placement first.
Then average over the placement defining \(S\), indicated by
brackets below. The same window estimate bounds its entropy.
Thus \(2\mathcal H(D)\) is at most
\[
 \frac{\tau}{L_0}\sum_{B\subset I}\left(
   \tfrac23\mathcal H(d_B)+
   \left\langle \tfrac13\mathcal H(e_B)+
                  \mathcal H(d_B\mid e_B)\right\rangle\right)
     +O(E_N).
\]
The law of \(e_B\) may depend on this placement.

Add \(6\mathbb E\log R_B(d_B)\) inside the sum. Suppress \(B\).
Use two copies of the log in
\[
 \tfrac23\big(\mathcal H(d)+3\mathbb E\log R(d)\big)
             \le\tfrac23\log B_1.
\]
Use the remaining four, by equality of the two marginals, in
\[
 \mathcal H(d\mid e)+2\mathbb E\log R(d)+2\mathbb E\log R(d')
       \le\mathbb E\log A(e).
\]
Finally \(\mathcal H(e)/3+\mathbb E\log A(e)\le(\log W)/3\).
These estimates hold for each placement, including when some
offsets have zero multiplicity away from the support. Divide
by two to obtain (4).

\subsection*{Inserting the weighted estimate}

Here are details connecting the entropy calculation to (2).
For the initial price \(\log|U|\), an interval of \(N\) dates
determines the ending state modulo \(3^N\) from its offsets,
since the power of two is invertible there. Bounded size leaves
\(O(1)\) lifts, and the ending state distinguishes paths.
Averaging these windows proves the initial bound up to
\(O(N/L)+o(N)\).

Suppose the previous price is
\(P=\sum_{j\ge0} b_j\log B_j\), where all its positive rows
have \textbf{two} origins, including \(j=1\) at this stage.
Put \(\tau=b_0/s+\sum_{j>0}b_j\), with \(s=2\) for the first
seven insertions and \(s=3\) for the last.
At each date with room on both sides use \(I,J\) as above.
Take a uniform path \(X\) and an independent conditional copy
\(Y\) given its list of offsets on \(J\). For their boundary
difference \(D\) on \(I\) we get
\[
  2\log q \le \sum_{B\subset J}\log|U_B|+\mathcal H(D)
          +\mathcal H(X,Y\mid D).
\]
Here \(X,Y\) denote the path indices. Given \(D\), the state of
\(X\) at the common endpoint determines that of \(Y\) there.
All paths are distinct at this date. Conditional on \(D\), the
support of \(X\) on \(I\) is therefore large enough to count
the pairs. Its possible offsets lie in \(U_B[d_B]\).
Applying the preceding bound to that support gives
\[
 \mathcal H(X,Y\mid D)
 \le L_0^{-1}\sum_{B\subset I}\mathbb E P(U_B[d_B])
                 +(\epsilon_1+o(1))N .
\]
This is a bound by the log of a support size, so the conditional
law need not be uniform.

Allocate \(b_j/\tau\) of \(\mathcal H(D)\) to each \(j>0\).
Use (3) and the weighted entropy bound with
\(\sum_d B_{j,2}(U[d])=B_{j+1,2}(U)\). For the remaining
\(b_0/(s\tau)\) use (3) and \(\sum_d R(d)^2=B_{1,2}\)
when \(s=2\), and (4) when \(s=3\). Thus the total past
contribution has price
\[
       (b_0/s)\,T_s(U)+\sum_{j>0}b_j\log B_{j+1,2}(U),
       \quad T_2=\log B_{1,2},\quad T_3=Q,
\]
summed over \(I\) and divided by \(L_0\), up to the stated
errors. All prices are nonnegative and \(O(|B|)\). Average
the common endpoint over its \((L-L_0-O(1))N+O(1)\) choices.
A block occurs in at most \(L_0 N+O(\sqrt N)\) past intervals
and \((1-\tau+\eta)N+O(\sqrt N)\) future intervals. After
division by two, the new price is half the sum of the above
past price and \((1-\tau)\log|U|\). This is the coefficient
recursion asserted in (2). The error divided by \(N\) is at
most \(\epsilon_1/2+O(\eta+1/L_0+L_0/L)+o(1)\). Choose
\(\epsilon_1,\eta\) small, then \(L_0\) large enough for
the preceding estimate and the margin, then \(L\) sufficiently
large. This completes the fixed number of insertions.

\subsection*{2. The 24-vertex count at a binary cut}

For each of three rows \(i\) use two slots with displacements
\(d_i,d_i-h\), respectively. In each slot take two ordered
pairs at that displacement. This gives exactly \(W\). Repeated
vertices count with multiplicity. We need the mixed inequality
for this array, including independent translations at all
vertices.

Work in a finite cyclic group and allow nonnegative weights.
For functions \(a,b\) write
\(R_{a,b}(u)=\sum_x a(x)b(x-u)\).
For a weight \(f\) put \(T(f)=\sum_h R_{f,f}(h)^3\). The
ordinary three-pair mixed inequality of
Part B, Sec. 1
applies to the six slots, with a slot function
\(R_{a,b}R_{c,d}\). For each such function, Cauchy over the
expanded sum gives
\[
       T(R_{a,b}R_{c,d})\le
           \sqrt{T(R_{a,b}^2)T(R_{c,d}^2)} .
\]
Also
\[
 T(R_{a,b}^2)\le
          \sqrt{T(R_{a,a}^2)T(R_{b,b}^2)}.                     \tag{5}
\]
Indeed, with unnormalized Fourier transform, the transform of
\(R_{a,b}\) is \(\widehat a\,\overline{\widehat b}\).
Cauchy in the convolution for the transform of its square yields
\[
 |\widehat{R_{a,b}^2}(\xi)|\le
  \sqrt{\widehat{R_{a,a}^2}(\xi)\widehat{R_{b,b}^2}(\xi)}.
\]
Both factors on the right are nonnegative. For group order \(m\),
\[T(f)=m^{-2}\sum_{\xi+\zeta+\nu=0}
 |\widehat f(\xi)\widehat f(\zeta)\widehat f(\nu)|^2.\]
A further Cauchy inequality proves (5). Taking the sixth roots
at the slot step proves the geometric mean bound over all
24 vertices. Large enough moduli give the integer version.
For indicators, \(T(R_{a,a}^2)\) is precisely \(W\) of the set.

The defining relations are equality of the two differences
in each slot and equality between rows of the differences
between slots. They have no extra solution multiplicity, since
\(d_i,h\) are read off the entries. At a modular cut, a solution
lifts to an integral array by lifting each direction, the common
shift and one entry of each pair. The remaining entries follow.
Consequently, as in Part B, Sec. 4,
after a lower array is chosen the next count is translated
vertex by vertex. The mixed inequality bounds it by the
homogeneous count when the allowed alphabets are the same.
This proves the product bound over complete groups, including
through fixed fragments. It also justifies the per-vertex
translation costs from unbounded excursions.

\subsection*{3. Counting the first two words together}

Keep the calendar, the shifts and the notation \(L,E,D,H_c,H_c^+\)
of Part B, Secs. 3--4.
Here \(L\) in a word is the five-date word. Let \(t=3^{12}\)
and \(n=2^{19}\). Use either the ordinary or extended high
alphabet \(J_c=H_c\) or \(H_c^+\), respectively. The two-word
prefix alphabet modulo \(256n\) is
\[
  U=\{t x+256 y:(x,c)\text{ one of the 41 leading letters},
                                     \ y\in J_c\}.
\]
The representatives \(x=Z_L/2+128c\) here have \textbf{not} been
reduced. In the extended case each added value has a unique
second marker \(s=1\), and the original subset has \(s=0\).

For each \(0\le d<256\) write
\(R_d(v)=R_U(td+256v)\). For every pair of leading
letters \((x,i),(y,j)\) with \(x-y=d+256k\), add
\(R_{J_i,J_j}(v-tk)\) to \(R_d(v)\). This is an equality
on \(\mathbb Z/n\), with no choice of lift left to make.
The first count is \(\sum_{d,v}R_d(v)^3\). For the second,
put \(g(d)=T(R_d^2)^{1/6}\) on \(\mathbb Z/256\). Then
\[
                   W(U)\le T(g).                                \tag{6}
\]
Indeed, reduce the three rows of two slots to their lower
displacements, stripping the unit \(t\). This gives a
three-pair configuration on \(\mathbb Z/256\). Its lifts in
the six slots solve translated three-pair equations on
\(\mathbb Z/n\), weighted by \(R_d^2\) in their respective
slots. Apply the mixed three-pair inequality. This retains
much of the loss from incompatible binary lifts at the first
cut.

{
\small
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Prefix & Exact \(B_1\) & Upper bound on \(W\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Ordinary & 37242866793076941 & \(8.26135\cdot 10^{63}\) \\
Extended & 130416097206762766 & \(1.51125\cdot 10^{66}\) \\
\end{longtable}\normalsize
}

\subsection*{4. A nonzero carry for the new count}

The following twelve-date \(D\) uses the common alphabet
\(H_0\). As in Part B, Sec. 5,
subtract a lifted array from the actual prefix and divide by
the prefix modulus. The resulting integer translations at the
vertices are multiplied by \(t\) at the next test. Call the
incoming carries zero if those translations themselves form
a valid integer array. Equivalently, the actual prefix is an
integer array.

At modulus \(m=n\) or \(2n\), form \(R,A,W_m\) for \(H_0\).
With zero carries there are \(W_n\) modular choices, of which
at most \(W_{2n}\) give an integer array. For nonzero carries
we claim corresponding upper bounds of \(\rho_n W_n\) and
\(\rho_{2n} W_{2n}\), where
\[
 \rho_m=\frac1{W_m}\max_{1\le h\le160}
       \sum_v A(v)^{5/2} A(v+th)^{1/2}.                         \tag{7}
\]
An integer array in particular passes the doubled-modulus test.
That test translates by the same integers and requires no
choice of signs for the incoming carries.

To prove (7), in one row each pair has an offset added to
its displacement. Write these four shifts, before multiplication
by \(t\), as \(a,b\) in one slot and \(c,d\) in the other.
At fixed outer displacement \(v\), sum the four translated
factors \(R\) over the row variable. Cauchy, grouping either
matching of the two slots, bounds this sum by
\[
    \sqrt{A(v+t(c-a))\,A(v+t(d-b))}
\]
or by the expression with \(c,d\) interchanged. The sign
convention is immaterial if used consistently. The factors
in the formula follow by squaring the two matched products
and shifting the summation variable. Thus all three rows
give six translated copies of \(\sqrt A\).

We can select the matchings so the six shifts are not all
equal. Otherwise, keeping two rows fixed and changing the
third, all four possible cross differences in each row equal
the same constant. This forces \(a=b,\ c=d\) in every row,
with common difference between slots. These are precisely
the zero-carry relations. The difference of any two of the
six selected shifts, before multiplication by \(t\), has
absolute value at most 160. In fact each is a signed sum
of four pair differences of the actual prefix, divided by
the prefix modulus, with the lifted array cancelling. This
is twice the four-entry range estimate of Part B, Sec. 5.
A nonzero difference persists modulo both moduli.

For completeness let \(f=\sqrt A\). Keep two factors with
different shifts and bound the other four by the mean of
their fourth powers. Each term now has the form \(x^4yz\)
at three shifts, with the shifts for \(y,z\) distinct.
If \(x\) uses either of these shifts the term is of type
\(x^5y\) after relabeling. Otherwise use
\[
 8x^4yz\le 3x^5y+xy^5+3x^5z+xz^5 .
\]
This follows from \(2yz\le y^2+z^2\) and
\(3x^4+y^4-4x^3y=(y-x)^2(y^2+2xy+3x^2)\).
Summing over \(v\), each fifth-power term is covered by (7)
using evenness of \(A\). This proves the claimed upper bounds.
The replay bounds \(\rho_n,\rho_{2n}\) by \(0.34189020\)
and \(0.29330085\), respectively.

\subsection*{5. Charging the second raised start}

Use a row with \(v\) vertex occurrences. For the unmarked and
marked twelve-date alphabets \(H_0,H_1\) call their modular
counts \(D_*,O_*\), with \(O_*\le D_*\). Let \(C,C^+\) be
upper bounds for the ordinary and extended two-word prefix
counts of Sec. 3. For the one-vertex and cube rows use the prices
of Part B, Sec. 6.
For \(B_1,W\) use the direct calculation in Sec. 3 above.

On the group \(LEEDD\) the last \(E\) at a vertex has
alphabet \(H_s\), where the marker is determined by the
extended lower prefix. Conditional on the lower array,
the mixed inequality costs at most
\(D_*\,u^{\#\{s=1\}}\), where \(u=(O_*/D_*)^{1/v}\).
Thus weight the extended prefix by one on the ordinary
subset and by \(u\) on the added letters. This weight is
\((1-u)1_{\rm ordinary}+u1_{\rm extended}\).
Expand multilinearly and use the mixed inequality on every
term. The resulting replacement for \(C^+\) is
\[
             C^\dagger=
      \big((1-u)C^{1/v}+u(C^+)^{1/v}\big)^v.                   \tag{8}
\]
Only the prefix cost has changed. The \(D_*\) for the last
\(E\) is still to be included. If exact outgoing carries are
required, multiply that same bound by the larger of the two
ratios of exact to modular counts for \(H_0,H_1\), or by their
upper bounds from doubled moduli for \(W\).

Use the transfer of Part B, (7).
Specifically, \(X_0=Y_0=1\) and
\[
 X_{j+1}=Y_j+z_0(X_j-Y_j),\qquad
 Y_{j+1}=\rho_mY_j+z_0\rho_z(X_j-Y_j),\qquad
 L_j(b)=Y_j+b(X_j-Y_j).
\]
Here \(z_0\) is the exact to modular ratio for \(H_0\) and
\(w\) the larger ratio for \(H_0,H_1\). For \(W\) substitute
the doubled to ordinary ratios, and use (7) of \textbf{this} part
at \(n,2n\) for the two shift factors. The transfer only
requires a simultaneous upper bound on the total count and
the count with exact outgoing carries, since \(X_j\ge Y_j\).
In particular, no transition is classified as exact simply
because it passes the doubled-modulus test.

Use \(b=w\) for the cube rows and \textbf{\(b=1\)} for \(B_1,W\).
The improved total prefix counts in Sec. 3 give no separate
improvement for exact lifts. The bounds for \(LEDD,LEDDD,LEEDD\)
are now
\[
       CD_*^2 L_2(b),\qquad CD_*^3 L_3(b),\qquad
                        C^\dagger D_*^3 L_2(w).
\]
For the one-vertex row omit the \(L_j\)\textquotesingle s. Formula (8) then
gives exactly the second-marker price of Part B.

\section*{D. Directional counts and the five groups}

\subsection*{1. A fractional power on a cube section}

Use the hypotheses and notation of the second pairing argument.
Logs are binary. For \(j=2,\ldots,8\) let \(k=j+1\) and
let \(B_j(U)\) count the ordinary \(k\)-cubes in an offset
alphabet \(U\), repeated vertices allowed. Write
\[
 F_j(d)=B_{j-1,2}(U\cap(U+d)),\qquad \sum_d F_j(d)=B_j(U).
\]
In other words, \(F_j(d)\) counts the cubes with one prescribed
direction. For any nonnegative function \(g\) of finite
support define
\[
           \mathcal E(g)=\sum_h \left(\sum_d g(d)g(d-h)\right)^2 .
\]
This is the weighted parallelogram count. We use
\(T_j(U)=\mathcal E(F_j^{t_j})\) with the following fixed
powers. They are numerical choices, with no optimality claim.

{
\small
\begin{longtable}[]{@{}lrrrrrrr@{}}
\toprule\noalign{}
Dimension \(k\) & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(16t_j\) & 13 & 12 & 11 & 10 & 10 & 10 & 9 \\
\end{longtable}\normalsize
}

Let \(b\) be the price vector before the last insertion in
Part B, Sec. 1
and \(c\) the vector after it, so \(c_j=b_{j-1}/2\) for
\(j\ge2\). Put \(s_j=t_j+1/4,\ z_j=1/s_j\). In the
price of Part C make
the two changes
\[
 \begin{split}
 c_0 &\longmapsto c_* = c_0+\sum_{j=2}^8 c_j(1-z_j),\\
 c_j\log B_j &\longmapsto
     \frac{c_j z_j}{4}\big(\log B_j+\log T_j\big)
                   \quad(2\le j\le8).                         \end{split}\tag{1}
\]
The three-pair and 24-vertex terms keep their previous
coefficients. The combined coefficient \(c_*\) is positive.
Only this combined coefficient is used to price the alphabet,
since some of the changes to \(c_0\) have negative sign.

\textbf{Why (1) works.} Use
\(\tau=b_0/3+\sum_{j=2}^8 b_{j-1}z_j=1-2c_*\) in the final
insertion. This lies strictly between zero and one. Pair the
paths with common future observations as in Part C.
For \(D\) the resulting list of differences, let \(d_B\)
be its offset on a past block \(B\). For each row \(j\),
allocate \(b_{j-1}z_j/\tau\) of the entropy of \(D\).
We claim
\[
 \mathcal H(D)+\frac{\tau}{L_0}\sum_B s_j\mathbb E\log F_j(d_B)
 \le\frac{\tau}{4L_0}\sum_B\big(\log B_j(U_B)+\log T_j(U_B)\big)
      +O((\eta+1/L_0)N)+o(N),                                 \tag{2}
\]
where the sections on the left are taken in \(U_B\).

Use the three-interval observation
exactly as in the earlier second pairing, replacing the
secondary window length \(2\tau N/3\) by \(\tau N/2\),
and the third length by \((\tau/2+\eta)N\), rounded up.
The future window still has length \((1-\tau+\eta)N\),
and the list \(D\) given the second difference is read
on \((\tau+\eta)N\) dates. Thus the local bound for
\(2\mathcal H(D)\), in units of \(\tau/L_0\) and averaged
over secondary placements, is
\[
     \tfrac12\mathcal H(d)+\tfrac12\mathcal H(e)+\mathcal H(d\mid e),
          \qquad e=d-d'.
\]
Add \(2s_j\mathbb E\log F_j(d)\). With the first term use
half a copy of the log, paying \(\tfrac12\log B_j\).
The remaining \(2t_j\) copies split equally over the
identically distributed \(d,d'\). With the conditional
entropy they cost at most
\(\mathbb E\log\sum_d F_j(d)^{t_j}F_j(d-e)^{t_j}\).
With the entropy of \(e\) this costs at most
\(\tfrac12\log T_j\). Divide by two to prove (2).
Rows may use different conditional copies of \(D\).
Their left sides involve only its common marginal law.
The remaining \(b_0/(3\tau)\) share uses the 24-vertex
argument unchanged. The final division by two in the
original path pairing proves (1).

\subsection*{2. Passing through binary cuts}

The complication is \(0<t_j<1\). Raising an average to
this power in general gives \textbf{more} than the average of
the powers. We retain the number of different integral
representatives of each modular difference.

Let \(U\subset aX+mY\), with integer \(a\) coprime to \(m\),
finite integer alphabets and \(X\) injective modulo \(m\).
Let \(F_X\) be the directional count in \(\mathbb Z/m\)
and \(F_Y,F_U\) the integer counts. Suppress \(j\) and write
\(t=t_j\). Define
\[
 L_X(u)=\#\{x-x':x,x'\in X,\ x-x'\equiv u\bmod m\},
 \qquad G_X(u)=F_X(u)^t L_X(u)^{1-t}.
\]
The set here counts \textbf{different differences}, with no
multiplicities. Then
\[
           \mathcal E(F_U^t)\le
              \mathcal E_{\mathbb Z/m}(G_X)\,\mathcal E(F_Y^t).   \tag{3}
\]

Write \(d=au+mv\) with \(0\le u<m\). A cube in \(U\) of
direction \(d\) reduces to a lower cube in \(X\) of direction
\(u\). For each such lower cube, an edge parallel to that
direction has actual difference \(u+mh\). Its upper edge
must have difference \(v-ah\). Once the lower cube is fixed,
the upper starting vertices form a translated \((k-1)\)-cube.
Indeed lift its lower starting face to an integer cube and
divide the discrepancies by \(m\), as in
the face argument.
The remaining upper endpoints are forced by \(d\).
The mixed cube inequality therefore bounds the upper count
by the geometric mean of the values \(F_Y(v-ah)\) over the
parallel edges. Replace it by the arithmetic mean. Averaging
over lower cubes gives a probability vector \(\pi_u(h)\),
independent of \(v\), supported on at most \(L_X(u)\) integers,
such that
\[
       F_U(au+mv)\le F_X(u)\sum_h\pi_u(h)F_Y(v-ah).
\]
Zero sections may be ignored. Subadditivity of the power
\(t\) and \(\sum_h\pi_u(h)^t\le L_X(u)^{1-t}\) give another
probability vector \(\nu_u\) with
\[
       F_U(au+mv)^t \le G_X(u)\sum_h\nu_u(h)F_Y(v-ah)^t.
\]
Expand the four factors of the parallelogram count. The
four lower residues must form a parallelogram. For each
fixed lower choice and each choice of shifts, the upper
variables obey a translated parallelogram equation. The
mixed inequality bounds their sum by \(\mathcal E(F_Y^t)\).
The weights of the shift choices sum to one. This proves (3).

For a union of at most \(R\) translates of \(U\), one must
also charge for the choice of translations before applying
(3). With \(v_j=2^k\), assign the translations to the
vertices, bound by the mixed inequality on the starting face
and average over the parallel edges as above. Summing over
the \(R^{v_j}\) assignments bounds the new directional count
at \(d\) by
\[
 R^{v_j}\frac1{R^2}\sum_{\alpha,\beta}F_U(d+\alpha-\beta).
\]
After taking the power \(t\), the same argument with at most
\(R^2\) shifts gives a charge of
\(R^{4t v_j+8(1-t)}\) in \(T_j\). Consequently the total
logarithmic translation coefficient in (1) becomes
\[
    \Omega_*=\frac{43}{12}+
       \sum_{j=2}^8 c_j\big(1-z_j+2z_j(1-t_j)\big).             \tag{4}
\]

\subsection*{3. Five groups and the lift representatives}

Keep the notation for words from
Part B, Secs. 3--4 and
write \(T=3^{12}\), \(n=2^{19}\), \(m_L=256\) for the numerical
constants. Write
\[
  \gamma=\log_2 3,\quad a=8-5\gamma,\quad d=12\gamma-19,\quad
  e=\log_2(128F/729).
\]
Here \(3d<a<4d\). Extend the calendar to
\(0\le e<a-2d\). The leading cut \(x=2a+r\), \(0\le r<d\),
still gives \(L\) since \(d+e<a\).
The successive twelve-date words start at
\(a+r,a+r+d,\dots\) until reaching \(2a\). Hence there
are three such words for \(r\ge a-3d\) and four otherwise.
The first is \(E\). Ignoring endpoints, the second is \(E\)
if \(r<e\), the third if \(r<e-d\), and the fourth never is.
A third \(E\) requires \(r<a-3d\).
At \(e=d\) the exact ratio \(F\) equals \(3^{18}/2^{26}\).

Set \(X=(e-a+3d)_+-(e-d)_+\),
\(Z=(e-d)_+\) and \(Y=\min(e,a-3d)-Z\), where \(x_+=\max(x,0)\).
The frequencies are per date, by length of the corresponding
rotation intervals. They account for all dates after weighting
by group lengths.

{
\small
\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Word & Dates & Frequency & Bound on \(T_j\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(LEDD\) & 41 & \(4d-a-X\) & \(AB^3\) \\
\(LEDDD\) & 53 & \(a-3d-Y-Z\) & \(AB^4\) \\
\(LEEDD\) & 53 & \(Y\) & \(ACB^3\) \\
\(LEED\) & 41 & \(X\) & \(ACB^2\) \\
\(LEEED\) & 53 & \(Z\) & \(AC^2 B^2\) \\
\end{longtable}\normalsize
}

Here \(A,B,C\) are the right-hand factors
\(\mathcal E_{\mathbb Z/m}(G_X)\) of (3) for the following
three integer alphabets at their indicated moduli. In the
table \(V=Z_L/2\) is the original five-date offset, \(c\)
marks the next raised start, \(Y_0\in H_0\) is the twelve-date
letter, and \(s\) marks the following raised start. A marker
is permitted only when the last height of the preceding word
is 1.

{
\small
\begin{longtable}[]{@{}llrr@{}}
\toprule\noalign{}
Factor & Representatives & Modulus & Size \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(A\) & \(3V-128c\) & 256 & 41 \\
\(B\) & \(Y_0\) & \(n\) & 4141 \\
\(C\) & \(3Y_0-(n/2)s\) & \(n\) & 5657 \\
\end{longtable}\normalsize
}

The recentering matters for the lift counts, which depend
on the integer representatives. To check it, write \(H_c\)
for a letter of the original twelve-date alphabet with marker
\(c\). We have
\[
                   H_c+(2T/3)c\in H_0 .
\]
For \(c=1\) change the first height from 2 to 1. This remains
legal since the first exponent is 2 and the next height is
at most 2. It preserves the last height. The raw offset increases
by \(T/3\), and undoing the subtracted \(T\) before halving adds
another \(T/2\) to the normalized change. Accordingly
\[
 T(V+128c)+256H_c
        =(T/3)(3V-128c)+256(H_c+2Tc/3).
\]
Apply the same identity with \(V,256,128,c\) replaced by the
recentered twelve-date letter, \(n,n/2,s\). It may be used
again at the next cut. Forgetting the restriction on the
recentered letter gives a product upper bound. These three
alphabets are injective modulo their moduli, checked directly
by enumeration. All remaining leading factors are odd and
the later summands are divisible by the corresponding modulus.
Common scalings and fixed translations preserve the integer
count. Thus (3) applies successively, including across fixed
fragments, proving the last column. At the final cut take
the remaining alphabet to be a singleton.

\subsection*{4. The other counts in the five groups}

For the unmodified counts \(|U|,B_1,W\) and for the
\(\log B_j\) part of each higher row use the original
alphabets and carries of
Part C, Secs. 3--5.
The first three groups keep their prices. Here are the details
for the two additional groups.

Let \(D_0,D_1\) denote the row counts on \(H_0,H_1\), and
\(D_0^+,D_1^+\) their extended counts. Let \(P,P^+\) denote
the two prefix bounds, and \(v\) the number of vertices. Write
\[
  \mathcal M(P,P^+;D_0,D_1)=
  ((1-u)P^{1/v}+u(P^+)^{1/v})^v,\qquad
                   u=(D_1/D_0)^{1/v}
\]
as in (8) of Part C. Use \(L_1(w)\) there for
one final \(D\) following an \(E\), with value 1 for the
one-vertex count. Then \(LEED\) costs at most
\[
       \mathcal M(P,P^+;D_0,D_1)\, D_0^2 L_1(w).
\]
For \(LEEED\) first set
\[
     R_i=\mathcal M(D_i,D_i^+;D_0,D_1),\qquad i=0,1.
\]
The cost is at most
\[
       \mathcal M(P,P^+;R_0,R_1)\, R_0 D_0^2 L_1(w).
\]
Indeed, starting from the last \(E\) and reading backwards,
each preceding marker is determined by the extended lower
letter. Given the earlier markers, the mixed inequality at
the middle \(E\) bounds the weighted count by the geometric
mean of the appropriate \(R_i\)\textquotesingle s. The preceding mixed
inequality now sees precisely the ratio \(R_1/R_0\).
The transfer for the last \(D\) is valid uniformly in these
choices since the last \(E\) still uses one of \(H_0,H_1\).
Every incoming carry to the last \(D\) is covered by the
earlier range calculation, which used only lengths and
ranges of the unshifted words. Ratios in \(\mathcal M\)
are taken between the chosen upper prices after rounding
the two rows separately. The replay checks their order.

\textbf{Long gaps between low dates.} For the bound on bad blocks in Part B we must also
check the modified prices. For a bad block of length \(\ell\), let \(R\) here bound
the number of possible integer offsets and also the number
of differences in their containing interval. We can take
\(\log R=\gamma\ell+O(\log(\ell+1))\).
For \(k'=j+1\), \(F_j(d)\le R^{k'}\) by choosing an origin
and \(k'-1\) neighbors. Thus \(B_j\le R^{k'+1}\) and
\(T_j\le R^{3+4t_j k'}\), the three free variables of the
parallelogram each costing at most \(R\). In the combined
bound the change to the leading coefficient cancels, since
\[
     1-z_j+\frac{z_j}{4}(k'+1+3+4t_jk')=k'+1.
\]
Consequently the bad-block price remains at most \(\log R\).
Indeed \(W\le B_1^4\) and a box with \(j\) directions and \(s\)
origins has at most \(R^{j+s}\) choices. Starting with exponent one
in Part B, each insertion leaves that exponent unchanged since the
added direction costs one free variable, offset by the future
coefficient. This reasoning also applies if row two is left unchanged.

\section*{E. Long simultaneous transfers and proof of Theorem 1}

\subsection*{1. The two simultaneous counts}
In this part only, \(A,B,D\) denote individual dates. Write
\(\gamma=\log_2 3\). A date with nominal phase \(\theta\) has normalized value
\(x=2^\theta\in[1,2)\). The next value is \(3x/k\) where
\(k=2\) if \(3x<4\), and \(k=4\) otherwise. Write \(c\)
for the digit \(2^{2-\bar h}\) after clipping. The three
letters are

{
\small
\begin{longtable}[]{@{}lrl@{}}
\toprule\noalign{}
Letter & Divisor \(k\) & Digits \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & 2 & 1, 2, 4 \\
B & 4 & 2, 4 \\
D & 4 & 1, 2, 4 \\
\end{longtable}\normalsize
}

For divisor four use B if \(4x>F\), D otherwise.
We have \(16/3<F<6\), so A always has all digits and is
always followed by B. Consecutive digits obey \(k c'\ge2c\).
In a word of length \(n\), the integer offset is computed by
starting \(Z=0,m=1\) and replacing
\[
                        (Z,m)\gets(3Z+mc,mk).
\]
We allow every starting digit at the beginning of a word.
At its end use the whole list of \(Z\bmod m\), \textbf{retaining
multiplicities}. This upper bound does not require the
reduction to be injective.

The two counts improved here are \(B_1\) and \(B_2\) in
Part B.
For \(V=6\) they count three ordered pairs with the same
displacement. For \(V=8\) they count three-dimensional
additive cubes. Denote by \(\partial\) the following integer
linear map on the \(V\) slots, numbered from zero. For six
slots use
\[
 (z_2-z_3-z_0+z_1,\ z_4-z_5-z_0+z_1).
\]
For eight, number vertices by three-bit strings and take
\[
 \begin{split}
 u&=z_3-z_1-z_2+z_0,\qquad v=z_5-z_1-z_4+z_0,\\
 w&=z_6-z_2-z_4+z_0,\qquad s=z_7-z_1-z_2-z_4+2z_0 .
 \end{split}
\]
In each case \(\partial z=0\) gives precisely the stated
pattern. Each map is onto over every cyclic group, by using
the remaining vertices after the free ones have been fixed.

\textbf{Why a modular count suffices.} Split a long block into
whole words. Reveal the digits one word at a time in forward
order. After fixing earlier choices, reduce the remaining
integer equations at the modulus of the new word, dividing
out earlier binary factors. Later words contribute zero
modulo this modulus. The common remaining power of three
is a unit there. The result is a fixed translate of the
equations \(\partial Z=0\). Since the map is onto, transfer
the translation to the individual vertex lists. The
mixed box inequality
bounds this count by the unshifted one, also with
nonnegative multiplicities. Dropping transitions between
words only enlarges the count. Repeating gives a product
upper bound on the long integer count.

\subsection*{2. Transfer through one date}

The state is an integer vector \(h\) and a mask \(M\) of
the vertices with previous digit four. Write \(C\) for the
vector of current digits. At each vertex a set mask bit
removes the \textbf{smallest} current digit, except at B after
a divisor-four date, where no digit is removed. An unset
bit never removes a digit. In fact at a preceding A the
new letter is B and a previous four forces four. After a
divisor-four date it only forces at least two, already true
at B. In particular removing two from the second B of BB
would be invalid.

Start with zero vector and empty mask. Propagate by
\[
          k h'=3h+\partial C,\qquad M'=\{i:C_i=4\}.                \tag{1}
\]
Only integral updates are permitted. Because \(k=2,4\),
this amounts to \(\partial C\equiv h\bmod k\).
Every integral terminal state is accepted. For a suffix
of length \(n\) and modulus \(m\), this counts exactly
the solutions of
\[
                       3^n h+\partial Z=0\bmod m                  \tag{2}
\]
with its incoming restrictions. Indeed after the first
digit write \(Z=3^{n-1} C+k Z'\). Reduction modulo \(k\)
first forces (1). After division by \(k\), (2) is precisely
the suffix condition with \(h'\). The empty word has modulus
one and contributes one. Thus this transfer enforces every
face equation simultaneously.

\subsection*{An upper bound when a carry leaves the table}

Let \(P(h,M)\) be the number of completions of the remaining
suffix. With \(a=P(0,\varnothing)\), \(b=P(0,\mathrm{all})\),
the mixed box inequality gives
\[
           P(h,M)\ \le\ a^{1-|M|/V} b^{|M|/V}.                    \tag{3}
\]
Use (2) and surjectivity to translate the vertex lists.
There are only two lists, according to the incoming bit.
The two homogeneous counts in the mixed inequality are
exactly \(a,b\). Each has multiplicities. The same estimate
holds with any upper bounds on these two numbers.

For six vertices retain both coordinates in \([-r,r]\).
For eight retain the states in which all six faces
\[
                   u,v,w,\quad s-v-w,s-u-w,s-u-v
\]
are in that interval. Hence \(|s|\le3r\).
Work backwards from the empty suffix. For a retained state
sum the next bounds over all admissible \(C\) in (1). For a
state outside the region use (3) at that suffix. The two
zero-carry counts needed for this are themselves retained.
The implementation takes the smaller of the direct and
mixed bounds on retained states as well. This is a backwards
induction on a finite suffix. No decay assumption about the
discarded states is used.

\subsection*{Exact normalization}

The integer transfer uses
\(S=2^{25}\) as denominator. Before a step, each stored value
\(p\) represents the bound \(Wp/S\) with \(0\le p\le S\)
and a common factor \(W\). Start at \(W=1,p=S\).
Sum the \(p\)\textquotesingle s over the possible next states. Write \(g\)
for the sum at each entry, \(g_0\) for the empty-mask zero
entry, \(g_1\) for its full-mask counterpart. Normalize by
\(W'=Wg_0/S\), rounding the direct entries up to
\(\lceil Sg/g_0\rceil\). Positivity of \(g_0\) is checked.
For (3) take an upper grid approximation to
\((g_1/g_0)^{1/V}\). The search tests the \(V\)-th power by
rounding \textbf{down} after each multiplication, so a passing
value is an upper bound. Multiply by that root once per mask
bit with upward rounding. The resulting caps are at most \(S\).
The empty-mask zero entry stays \(S\), so its final upper
bound is the product of the recorded \(g_0/S\).

The number of possible digit tuples in each residue list
is checked to be at most 729. Every sum is therefore at
most \(729S\). Even the numerator with upward rounding
is below \(729S^2+729S<2^{64}\). All subsequent products
of factors and bounds for logarithms use integer or rational
arithmetic in Python.

At eight vertices the 48 permutations of axes and flips of
bits act on the masks and the discrepancy classes. For an
integer vector of vertex values, subtract its affine cube
agreeing at \(0,1,2,4\). The remainder is
\((0,0,0,u,0,v,w,s)\). Affine cubes are preserved by all
48 operations, so transforming this representative and
recomputing \(\partial\) gives a well-defined action.
It preserves the region since it permutes the six faces
up to signs. The graph records the \textbf{inverse} slot
permutation to express each mask at the chosen representative.
The comparison run disables these identifications.

\subsection*{3. Two long words and their grouping}

Use the following induced rotation.
In multiplicative coordinates put
\[
           A_0=3^{665}/2^{1054},\qquad B_0=2^{485}/3^{306}.
\]
The two intervals \([1,B_0)\), \([B_0,A_0B_0)\) give first
returns after 665 or 306 dates respectively. Their images
are obtained by multiplication by \(A_0\) or \(1/B_0\).
The integer check of the powers of three covers the
circle and verifies the common divisor pattern on each
interval up to the return. Explicitly, propagate the two endpoints by the divisor at the
left endpoint. The images stay in \([1,2)\) with the right endpoint
allowed to equal 2. Each intermediate left endpoint after the start
is at least \(A_0 B_0\), and the final endpoints have the specified
values. Coverage follows also by disjointness of the first-return
towers and their total logarithmic length one.
For the digit cap use its left
endpoint and \(F=5.82\). At each date this permits a superset
of the digits at any other point of that interval, for all
eight rows in the table. Throughout each interval the
divisors agree, so the normalized value is increasing as a
function of the initial value at every such date.

Write \(\alpha=\log_2 A_0,\ \beta_0=\log_2 B_0\).
The integer comparisons \(A_0^{23}<B_0<A_0^{24}\) give
\(23\alpha<\beta_0<24\alpha\). After a short word the
log coordinate lies in \([0,\alpha)\). Adding \(\alpha\)
until reaching \(\beta_0\) gives \textbf{23 or 24} long words.
Use \(8+8+7\) or \(8+8+8\) in each such run. Allow different
blocks to be cut at different places when bounding \(B_1,B_2\)
and the other rows. At the ends of a block drop bounded
pieces for each calculation. A suffix of seven long words
has exactly the same bound as the last seven of the run of
eight, since the first letter is A.

Here are ceilings for the base-three log cost divided by
the number of dates. They come from the \href{../scripts/carry_transfer.txt}{six integer
entries} on scale \(10^{10}\).

{
\small
\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
Count & Radius & 7 long & 8 long & 1 short \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(B_1\) & 24 & 2.0276411480 & 2.0276025903 & 2.0326834957 \\
\(B_2\) & 16 & 1.7539582549 & 1.7539116361 & 1.7598030007 \\
\end{longtable}\normalsize
}

Denote the larger of the two long costs by \(l_i\), and the
short cost by \(s_i\), for \(i=1,2\). The total per-date
upper contribution of row \(i\) before its coefficient is
\[
                   665\beta_0 l_i +306\alpha s_i.                  \tag{4}
\]
Indeed the frequencies of the two initial intervals per
date are their log lengths by irrational rotation, and
\(665\beta_0+306\alpha=1\). All calendar cuts here are
fixed independently of the size parameter \(M\). As in
the clipping step,
the \(o(N)\) ambiguous dates and all bounded groups meeting
them can be fixed at \(o(N)\) bit cost in a window of length
\(LN\), with \(L\) fixed and \(N=\lceil\log_3 M\rceil\).
So can the bounded fragments at \(O(N/\lceil\sqrt N\rceil)\)
block ends. Fixed choices can be charged as translations.
For counting frequencies it is harmless to include the
nonnegative nominal costs on omitted pieces or bad blocks.

\subsection*{4. Substitution in the entropy estimate}

Take the coefficients \(c_i\) of Part B, Sec. 1
after seven insertions using two origins and one using three.
Make the replacement of Part C, (1)
for \(\log B_1\), giving coefficients \(c_1/3\) for the
three pairs and \(c_1/6\) for the 24-vertex count \(W\).
Apply Part D, (1)
only for rows \(3\le j\le8\). For \(j=2\) retain the original
coefficient \(c_2\) on \(\log B_2\). Explicitly the last
insertion allocates \(b_1/\tau\) of the difference entropy
to that row and uses the first reading of the difference
list, with
\(\sum_d B_{1,2}(U\cap(U+d))=B_2(U)\).
Here \(b\) is the previous price vector and
\(\tau=b_0/3+b_1+\sum_{j=3}^8 b_{j-1}z_j\).
This gives alphabet coefficient \(76409/212992=(1-\tau)/2\)
and translation charge \(\Omega=4610495/1277952\).
The bad-block price remains at most the log of its full
range by the same coefficient identities.

Use (4) for the two counts with coefficients \(c_1/3,c_2\).
For the rest use the five groups and prices from
Part D, Secs. 3--4.
Set \(a=8-5\gamma,\ d=12\gamma-19,\ e=\log_2(128F/729)\).
In our range \(d<e<a-2d\), so only three groups have
nonzero frequency. The remaining costs are in \textbf{bits per
group}, after coefficients.

{
\small
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Group & Frequency per date & Remaining cost below \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(LEEDD\) & \(a-2d-e\) & 32.5167626890 \\
\(LEED\) & \(4d-a\) & 25.2681924707 \\
\(LEEED\) & \(e-d\) & 32.7936152183 \\
\end{longtable}\normalsize
}

Let \(p\) be the sum of the three frequency times cost
products divided by \(\gamma\), plus the two weighted
terms from (4). With \(\lambda\) equal to the proposed
fraction, set \(\lambda'=\lambda+10^{-9}\) and
\(z=\lambda'/(0.585+\lambda')\).
If the conclusion fails along unbounded \(M\), the same
excursion and window argument
gives
\[
 \frac{\log k}{\log M}
 \le p+\frac{\Omega}{\gamma}
  \left((\gamma-1)\log_2\frac1{1-z}
                     +\lambda'\log_2\frac1z\right)
           +\frac{10^{-7}}\gamma+o(1).
\]
The coefficient of the omitted bad fraction is negative.
The rational replay checks this
sign and the table in Theorem 1 for the constant part of the bound.
The first five are below \(0.49999\) and the last three are below \(0.4999995\), a contradiction.

\textbf{Verification.} To make the last inequality explicit, divide the path bound by
\(\log_2 M\sim \gamma N\), taking the tolerance in Part C to be
\(10^{-7}\). Bad blocks add at most \(\beta\) after division. Their
removal from the excursion allowance subtracts
\(\beta\Omega\log_2(1/z)/\gamma\), which more than pays for them.
The path thinning changes the left side by \(o(1)\). Constants in
the separation argument may depend on the fixed window length,
chosen before sending \(M\) to infinity.

The two calendars are coupled through the same
\(F\). Direct rational comparison at every date on both long return
intervals shows that changing \(5.82\) to \(5.8207\) leaves the two
upper words identical. Only the short-group frequencies and excursion
penalty need to be evaluated anew. The script checks this equality
before computing the three extra rows. For example at \(5.8207\)
the base contribution is below \(0.4999964145\), increasing to
less than \(0.4999993675\) after the penalty and tolerance.
We use the same \(10^{-7}\) entropy tolerance throughout Part E.

The supplement provides exact arithmetic replays for the tables.
For a cube choose an origin and its first direction, then recurse
on the intersection of the set with its translate. This also gives
each one-direction section. On the 41-letter alphabet track the
tag count with multiplicity in this recursion. For the larger
alphabets the code groups equal sections, checking integer widths.
Correlations use carry-free decimal multiplication with precision
chosen to retain the whole product. In Part C group the 256 lower
residues by identical lists of shifts and multiplicities after
removing a common factor. This leaves 77 nonempty types in each
of the two prefix tests. Roots used in upper bounds are rounded
outward by integer power comparison. In the fractional calculation
the test for a numerator \(u\) over 256 raises the desired inequality
to the sixteenth power. Logarithms are enclosed by a rational
series after extracting powers of two. All final inequalities are
strict rational comparisons.

The Lean supplement proves the mask and suffix rules, face identities,
rounding inequalities, run lengths, frequency identity, arithmetic
width and the last exponent and ordinary-peak comparisons. The
enumerations and the analytic argument remain outside Lean.

\section*{References}
\begin{enumerate}
\item G. Freund. \href{https://github.com/GettysburgResearch/collatz/blob/88472494c5b017a54eb5ae72f1de1162deead7ed/research/gln-collatz-20261229/intersections/Calendar.md}{Calendar} and \href{https://github.com/GettysburgResearch/collatz/blob/bd700a4590ac5459c702c9c3e4fbab1235836bed/research/escape-dec29/Boxes.md}{Boxes}, research notes (2026).
\item orbit\_ledger. \href{https://rstation.ai/problems/collatz/papers/515/v1}{Positive occupation above seventeen times the minimum in large Collatz cycles}. rStation 515, v1 (2026), Lemma 3 and Appendix A.
\item Y. Bilu. \href{https://arxiv.org/abs/0907.2098}{The many faces of the Subspace Theorem}. S\'eminaire Bourbaki, Expos\'e 967, Theorem 2.3.
\item OpenAI. \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean}{Arithmetic tensor geometry, periods and transcendence}, curve-period field and theorem \texttt{irrationality\_exponent} (2026).
\end{enumerate}

\section*{Research support}
We welcome support from AI research laboratories for model access and computing time to extend these arguments and their formal verification.
\end{document}